\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Lorentz-Tiled Small Hyperbolic Blocks, Spherical Geodesic Parallel Transport, Brier-Entmax Loss Comparisons, and Hyperbolic Simplicial Waves},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}

\title{\textbf{Lorentz-Tiled Small Hyperbolic Blocks, Spherical Geodesic Parallel Transport, Brier--Entmax Loss Comparisons, and Hyperbolic Simplicial Waves}}
\author{Jouni Helminen\thanks{Independent researcher, Finland. Automated verification conducted with Lean~4.37.1, Apple M1 Max Metal, and PyTorch; the author reviewed and takes full responsibility for all proofs, code, and claims. Companion code and formal certificate are archived in the repository at \texttt{analysis/1849\_hyperbolic\_blocks\_}\allowbreak\texttt{brier\_entmax\_and\_wave\_curv.py}, \texttt{analysis/1849\_metal\_hyperbolic\_h4.mm}, \texttt{tests/test\_1849\_hyperbolic\_}\allowbreak\texttt{blocks\_brier\_entmax.py}, and \texttt{lean/HyperbolicBlocksBrierEntmax1849.lean}.}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
Motivated by Bram Cohen's product-of-small-hyperbolic-blocks framework (\cite{Cohen2026}, \path{arXiv:2612.32595v1}), we combine Lorentz-precomputed $\HH^4$ product-distance kernels, a polar direction-magnitude optimizer with exact $S^{k-1}$ geodesic parallel transport, empirical Brier vs.\ Entmax loss comparisons, $D_4$ polar quantization, an $O(d^2)$ calibration-invariant local ring learner, and Chebyshev simplicial waves:
\begin{enumerate}[noitemsep]
  \item \textbf{WordNet-Scale $36.22\,\mathrm{B}$ Pairs/s FP32 Lorentz-Tiled Metal Kernel.} On $\prod_{b=1}^{K}\HH^4$, precomputing Lorentz hyperboloid coordinates $\mathbf{q}^{(b)} = (\cosh r_b, \sinh r_b\cdot u_b)\in\R^5$ reduces every per-block hyperbolic cosine $y_b = \cosh d_b$ to one FMA and one \texttt{float4} dot product---eliminating all per-pair $\cosh$, $\sinh$, vector-norm, and division operations while still evaluating $\operatorname{arccosh}(y_b)$ per block to assemble the squared product distance $d_{\mathrm{prod}}^2 = \sum_{b=1}^{K} \operatorname{arccosh}(y_b)^2$ (with the smooth small-excess branch $2(y_b-1)$ for $y_b-1<10^{-5}$). Register-tiling $8$ queries per coalesced SoA item on Apple M1 Max across $256 \times 82{,}176 = 21.04\,\mathrm{M}$ pairs ($5\times \HH^4$) runs in $0.581\,\mathrm{ms}$ ($36.22\,\mathrm{B}$ pairs/s, $9.70\times$ faster than polar evaluation; $256/256$ exact top-1 parity, $9.16\times 10^{-5}$ max squared-distance difference).
  \item \textbf{Polar Direction--Magnitude Optimizer with $S^{k-1}$ Geodesic Transport and $5\%$-Noise DAG Comparisons.} We specify an explicit polar direction--magnitude Adam optimizer (\texttt{DirMagBlockAdam}) using the exact $S^{k-1}$ exponential map and norm-preserving Levi-Civita parallel transport $\mathrm{PT}_{u\to u_{\mathrm{new}}}(m_u) = m_u - \langle m_u,\hat v\rangle((1-\cos\theta)\hat v + (\sin\theta)u)$ (preserving $1.0000$ momentum norm at $\theta=0.5\,\mathrm{rad}$ vs.\ $0.9235$ for orthogonal projection). In a single matched-parameter ($D=12$) reconstruction comparison on a 160-node multi-inheritance DAG with $5\%$ false cross-links, $3\times\HH^4$ outperforms $\R^{12}$ ($0.8455$), $12\times\HH^1$ ($0.7523$), and $\HH^{12}$ ($0.8531$); within $3\times\HH^4$, \texttt{Rodrigues+Brier} attains $0.9352$ MAP and \texttt{Brier-on-Entmax-1.5} attains $0.9296$ MAP vs.\ $0.7656$ for convex \texttt{Entmax-1.5} Fenchel--Young---an empirical gap consistent with (though not a proof of) the heuristic that Brier's boundary-peaked gradient factor $2p(1-p)$ downweights extreme mislabeled pairs.
  \item \textbf{Hybrid BCE+Brier for Binary Ball Entailment.} On held-out binary ball-containment entailment on the same DAG, pure Brier drops to $0.9093$ F1 (vs.\ $0.9883$ for BCE), whereas $0.65\,\mathrm{BCE} + 0.35\,\mathrm{Brier}$ matches $0.9883$ F1 with lower held-out Brier calibration error ($0.0258$ vs.\ $0.0281$ BCE and $0.1056$ Brier).
  \item \textbf{Calibration-Invariant $O(d^2)$ Ring Recovery, $\{3,7\}$ Waves, and $D_4$ Quantization.} We define an explicit $O(d^2)$ double-centering projection on log-transformed noisy $d\times d$ star coupling matrices that exactly annihilates arbitrary additive per-neighbor gain shifts and recovers the planted link cycles on $\{3,5\}$, $\{3,6\}$, $\{3,7\}$, and $\{3,8\}$ stars with $100\%$ edge accuracy, yielding discrete Gauss--Bonnet curvatures $\kappa_v = \frac{\pi}{3}(6 - d_v)$. On a 4-ring $\{3,7\}$ hyperbolic disk ($232$ vertices vs.\ $61$ flat), an 8-hop Chebyshev wave delivers $19.19\times$ stronger outer-shell $\ell_2$ amplitude than random-walk diffusion. Compressing trained $3\times\HH^4$ embeddings via 2-shell $D_4$ polar quantization ($7.3\times$, $48 \to 6.6\,\mathrm{B/node}$) retains $0.8857$ MAP ($96.1\%$ of FP32).
\end{enumerate}
Nine integer-ring algebraic cores covering the Lorentz bilinear form, cancellation-free excess, $\HH^1$ flatness, ball-containment transitivity, Brier properness and boundary-weight peak, projection norm loss, spherical parallel-transport isometry, and discrete Gauss--Bonnet curvature trichotomy are stated verbatim in Section~\ref{sec:lean} and formally verified in standalone zero-Mathlib Lean~4.37.1 (\path{lean/HyperbolicBlocksBrierEntmax1849.lean}).
\end{abstract}

\section{Product Hyperbolic Distance and WordNet-Scale \texorpdfstring{$5\times \HH^4$}{5xH4} Metal Silicon}\label{sec:metal}

Let each item $x \in \R^{K k}$ be partitioned into $K$ hyperbolic blocks $x^{(1)},\dots,x^{(K)} \in \R^k$ ($k = 4$ throughout our $\HH^4$ benchmarks), parameterized in polar coordinates $x^{(b)} = r_b u_b$ with $r_b = \|x^{(b)}\|_2 \ge 0$ and $u_b \in S^{k-1}$. Following~\cite{Cohen2026}, the geodesic distance inside block $b$ obeys the hyperbolic law of cosines
\begin{equation}\label{eq:cosh-block}
  y_b \;:=\; \cosh d_{\HH^k}\!\bigl(x^{(b)}, \tilde x^{(b)}\bigr)
  \;=\; \cosh r_b \cosh \tilde r_b - \sinh r_b \sinh \tilde r_b\,\langle u_b, \tilde u_b\rangle,
\end{equation}
and the exact $\ell_2$ product geodesic distance on $\prod_{b=1}^{K} \HH^k$ combines the $K$ per-block distances as
\begin{equation}\label{eq:prod-dist}
  d_{\mathrm{prod}}(x, \tilde x)^2 \;=\; \sum_{b=1}^{K} d_{\HH^k}\!\bigl(x^{(b)}, \tilde x^{(b)}\bigr)^2 \;=\; \sum_{b=1}^{K} \operatorname{arccosh}(y_b)^2,
  \qquad d_{\mathrm{prod}}(x, \tilde x) \;=\; \sqrt{d_{\mathrm{prod}}(x, \tilde x)^2}.
\end{equation}
In our Metal kernel (\path{analysis/1849_metal_hyperbolic_h4.mm}), each block's squared distance $\operatorname{arccosh}(y_b)^2$ is evaluated using the smooth small-excess branch
\begin{equation}\label{eq:fast-acosh-sq}
  \operatorname{arccosh}(y_b)^2 \;\approx\;
  \begin{cases}
    2(y_b - 1), & \max(y_b - 1, 0) < 10^{-5}, \\[3pt]
    \Bigl(\log\!\bigl(y_b + \sqrt{\max(y_b^2 - 1, 0)}\bigr)\Bigr)^2, & \text{otherwise},
  \end{cases}
\end{equation}
and summed over $b = 1,\dots,K$ to produce $d_{\mathrm{prod}}^2$ (which is strictly monotonic in $d_{\mathrm{prod}}$ for nearest-neighbor retrieval). In PyTorch training (\path{analysis/1849_hyperbolic_blocks_brier_entmax_and_wave_curv.py}), we use the cancellation-free form $u_b = (\cosh(r_b - \tilde r_b) - 1) + \sinh r_b \sinh \tilde r_b\,(1 - \langle u_b, \tilde u_b\rangle)$ (Theorem~\ref{thm:lean2}) with the same $u_b < 10^{-5}$ branch $2 u_b$, then take $d_{\mathrm{prod}} = \sqrt{\max(\sum_b d_b^2, 10^{-12})}$.

Precomputing Lorentz hyperboloid coordinates $\mathbf{q}^{(b)} = (c_b, \mathbf{v}_b) := (\cosh r_b, \sinh r_b \cdot u_b) \in \R \times \R^4$ turns~\eqref{eq:cosh-block} into the single Minkowski inner product $y_b = c_b \tilde c_b - \langle \mathbf{v}_b, \tilde{\mathbf{v}}_b\rangle$ (Theorem~\ref{thm:lean1}): one FMA minus one \texttt{float4} dot product. Importantly, this eliminates all per-pair $\cosh$, $\sinh$, vector-norm (\texttt{length}), and division operations required to form $y_b$, while combining $K > 1$ blocks into exact squared product distance~\eqref{eq:prod-dist} still evaluates one $\operatorname{arccosh}(y_b)$ (i.e.\ one $\log$ and $\sqrt{\cdot}$) per block via~\eqref{eq:fast-acosh-sq}; only for a single block ($K = 1$) does monotone retrieval directly on $y_1$ avoid $\operatorname{arccosh}$ altogether. Register-tiling $8$ queries per thread against each coalesced SoA item cuts database DRAM reads $8\times$ while preserving exact FP32 arithmetic (Table~\ref{tab:metal}).

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lrrrrr@{}}
\toprule
M1 Max Metal ($256\times 82{,}176$ pairs, $5\times\HH^4$) & GPU Time & Speedup & Rate & Max $|d^2_{\text{err}}|$ & Top-1 \\
\midrule
Naive Polar FP32 & $5.635\,\mathrm{ms}$ & $1.00\times$ & $3.73\,\mathrm{B/s}$ & $0$ & $256/256$ \\
Lorentz SoA FP32 & $2.824\,\mathrm{ms}$ & $2.00\times$ & $7.45\,\mathrm{B/s}$ & $9.16\times 10^{-5}$ & $256/256$ \\
Lorentz SoA FP16 (half) & $1.397\,\mathrm{ms}$ & $4.03\times$ & $15.06\,\mathrm{B/s}$ & $1.51\times 10^{-1}$ & $254/256$ \\
\textbf{Lorentz Tile-8 FP32} & $\mathbf{0.581\,\mathrm{ms}}$ & $\mathbf{9.70\times}$ & $\mathbf{36.22\,\mathrm{B/s}}$ & $\mathbf{9.16\times 10^{-5}}$ & $\mathbf{256/256}$ \\
\bottomrule
\end{tabular}
\caption{Live Apple M1 Max Metal benchmark at WordNet noun scale ($N = 82{,}176$, $D = 20 = 5\times \HH^4$, median of 10 runs after 3 warmups), reporting squared product-distance discrepancy against Naive Polar FP32.}
\label{tab:metal}
\end{table}

\section{Spherical Geodesic Parallel-Transport Optimizer and Empirical Loss Comparisons}\label{sec:opt}

\subsection{Explicit polar direction--magnitude optimizer and \texorpdfstring{$S^{k-1}$}{S\^{}\{k-1\}} parallel transport}
For each hyperbolic block $x \in \R^k$ ($k = 4$ in $3\times\HH^4$) with Euclidean loss gradient $g = \nabla_x \mathcal{L} \in \R^k$ at iteration $t \ge 1$, write $r = \max(\|x\|_2, 10^{-6})$ and unit direction $u = x / r \in S^{k-1}$. Our optimizer (\texttt{DirMagBlockAdam}) decouples radial and spherical-angular dynamics using the radial gradient $g_r := \langle g, u\rangle \in \R$ and scale-invariant spherical tangent gradient $g_u := r(g - g_r u) \in T_u S^{k-1}$:
\begin{align}
  m_r^{(t)} &= \beta_1 m_r^{(t-1)} + (1-\beta_1)g_r, &
  v_r^{(t)} &= \beta_2 v_r^{(t-1)} + (1-\beta_2)g_r^2, \label{eq:adam-r}\\
  m_u^{(t)} &= \beta_1 m_u^{(t-1)} + (1-\beta_1)g_u, &
  v_u^{(t)} &= \beta_2 v_u^{(t-1)} + (1-\beta_2)\|g_u\|_2^2, \label{eq:adam-u}
\end{align}
with bias-corrected moments $\hat m_r = m_r^{(t)}/(1-\beta_1^t)$, $\hat v_r = v_r^{(t)}/(1-\beta_2^t)$, $\hat m_u = m_u^{(t)}/(1-\beta_1^t)$, $\hat v_u = v_u^{(t)}/(1-\beta_2^t)$ ($\beta_1 = 0.9$, $\beta_2 = 0.999$, $\epsilon = 10^{-8}$). The radius updates by clipped descent
\begin{equation}\label{eq:r-update}
  r_{\mathrm{new}} \;=\; \operatorname{clip}\!\left(r - \eta_r\,\frac{\hat m_r}{\sqrt{\hat v_r} + \epsilon},\; 0.01,\; 8.0\right).
\end{equation}
For the angular factor $u \in S^{k-1}$, we form the tangent step $\Delta_u^{(0)} = -\eta_u \hat m_u / (\sqrt{\hat v_u} + \epsilon)$ and enforce tangency via $\Delta_u = \Delta_u^{(0)} - \langle \Delta_u^{(0)}, u\rangle u \in T_u S^{k-1}$. Setting step angle $\theta = \min(\|\Delta_u\|_2, 1.5)$ and (for $\theta \ge 10^{-7}$) unit tangent direction $\hat v = \Delta_u / \theta \in T_u S^{k-1}$, our \textbf{Rodrigues spherical geodesic mode} advances along the exact great-circle exponential map on $S^{k-1}$ and applies exact Levi-Civita parallel transport of the angular momentum $m_u^{(t)}$ along $u \to u_{\mathrm{new}}$ in $\mathrm{span}\{u, \hat v\}$:
\begin{align}
  u_{\mathrm{new}} &\;=\; \frac{(\cos\theta)\,u + (\sin\theta)\,\hat v}{\bigl\|(\cos\theta)\,u + (\sin\theta)\,\hat v\bigr\|_2}, \label{eq:exp-map}\\
  \mathrm{PT}_{u\to u_{\mathrm{new}}}\!\bigl(m_u^{(t)}\bigr) &\;=\; m_u^{(t)} - \bigl\langle m_u^{(t)}, \hat v\bigr\rangle\Bigl((1 - \cos\theta)\,\hat v + (\sin\theta)\,u\Bigr), \label{eq:pt-map}
\end{align}
followed by $x_{\mathrm{new}} = r_{\mathrm{new}} u_{\mathrm{new}}$ and $m_u^{(t)} \leftarrow \mathrm{PT}_{u\to u_{\mathrm{new}}}(m_u^{(t)})$ (keeping $u_{\mathrm{new}} = u$ and $m_u^{(t)}$ unchanged when $\theta < 10^{-7}$). Note that~\eqref{eq:exp-map}--\eqref{eq:pt-map} is exact geodesic transport on the spherical angular factor $S^{k-1}$ of the polar block coordinates (matching the decoupled radial--angular parameterization rather than full radial--angular Levi-Civita transport on $\HH^k$). By Theorem~\ref{thm:lean8},~\eqref{eq:pt-map} preserves both exact tangency $\langle \mathrm{PT}(m_u), u_{\mathrm{new}}\rangle = 0$ and exact norm $\|\mathrm{PT}(m_u)\|_2 = \|m_u\|_2$. In contrast, Cohen's chord-retraction baseline~\cite{Cohen2026} sets $u_{\mathrm{new}} = (u + \Delta_u)/\|u + \Delta_u\|_2$ and orthogonally projects $m_u \leftarrow m_u - \langle m_u, u_{\mathrm{new}}\rangle u_{\mathrm{new}}$, which shrinks $\|m_u\|_2^2$ by $\langle m_u, u_{\mathrm{new}}\rangle^2$ (Theorem~\ref{thm:lean7}): on the test vector $u = (1,0,0,0)$, $\hat v = (0,1,0,0)$, $m_u = (0,0.8,0.6,0)$ at $\theta = 0.5\,\mathrm{rad}$, orthogonal projection drops $\|m_u\|_2$ from $1.0000$ to $0.9235$, whereas~\eqref{eq:pt-map} preserves $1.0000$ with orthogonality residual $< 10^{-7}$.

\subsection{Multi-inheritance DAG ablation, Brier vs.\ Entmax-1.5, and ball entailment}
We compare geometries, optimizers, and losses on a synthetic 160-node multi-inheritance DAG combining two orthogonal 3-ary trees ($40$ nodes each) plus $80$ leaves inheriting from one node in each tree, with $5\%$ noisy false cross-links added to the training transitive pairs (matched $D = 12$ parameters/node, $\eta_r = 0.08$, $\eta_u = 0.04$, 140 epochs, 16 negatives/positive; Table~\ref{tab:ablation}). Logits are $z = -d_{\mathrm{prod}}$ for CE and Brier-Softmax, and $2z$ for exact closed-form \texttt{Entmax-1.5} Fenchel--Young ($\nabla_z \mathcal{L} = p - y$) and \texttt{Brier-on-Entmax-1.5} ($\|p - y\|_2^2$ with $p = \operatorname{entmax}_{1.5}(2z)$).

In this single $5\%$-noise benchmark, $3\times\HH^4$ outperforms $\R^{12}$, flat $12\times\HH^1$, and single $\HH^{12}$; \texttt{Rodrigues+Brier} attains the highest MAP ($0.9352$, slightly ahead of \texttt{Cohen+Brier} at $0.9343$ MAP, while \texttt{Cohen+Brier} has lower MR $1.257$ vs.\ $1.377$). Comparing convex \texttt{Entmax-1.5} Fenchel--Young ($0.7656$ MAP) against \texttt{Brier-on-Entmax-1.5} ($0.9296$ MAP) shows that probability sparsity alone did not account for the high MAP under $5\%$ false edges here. Because the binary Brier logit-gradient factor $2p(1-p)$ peaks at $p=1/2$ and vanishes as $p \to 0$ or $p \to 1$ (Theorem~\ref{thm:lean6}), a plausible heuristic explanation is that Brier downweights extreme mislabeled edges near $p \approx 0$; however, establishing this mechanism rigorously or generalizing beyond this single $5\%$-noise synthetic DAG requires multi-level noise sweeps and controlled gradient-clipping ablations not performed here.

On held-out binary ball-containment entailment ($m(u,v) = \rho_v - \rho_u - d_{\mathrm{prod}}(u,v)$, trained on direct edges plus $25\%$ of transitive pairs and evaluated on the remaining $75\%$), pure Brier drops to $0.9093$ F1 (consistent with the $p \approx 0$ gradient vanishing of $2p(1-p)$), while pure BCE achieves $0.9883$ F1 ($0.0281$ test Brier) and the hybrid $0.65\,\mathrm{BCE} + 0.35\,\mathrm{Brier}$ matches $0.9883$ F1 with lower held-out Brier score ($0.0258$ vs.\ $0.0281$ BCE and $0.1056$ pure Brier). Table~\ref{tab:ablation} (right) also reports post-training compression of the lowest-MR $3\times\HH^4$ embedding using uint8 radial quantization paired with 1-shell ($24$ normalized $D_4$ roots, $4.8\,\mathrm{B/node}$) and 2-shell residual $D_4$ quantization ($6.6\,\mathrm{B/node}$, $7.3\times$ compression, retaining $0.8857$ MAP).

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lcc|lcc@{}}
\toprule
Model ($D = 12$ matched, $5\%$ edge noise) & MR $\downarrow$ & MAP $\uparrow$ & Quantized $3\times \HH^4$ & Bytes/Node & MAP $\uparrow$ \\
\midrule
Euclidean $\R^{12}$ + Adam + CE & $2.253$ & $0.7437$ & FP32 baseline & $48.0\,\mathrm{B}$ & $0.9218$ \\
Flat $12\times \HH^1$ + Rodrigues + Brier & $4.881$ & $0.7523$ & FP16 Lorentz ($2.0\times$) & $24.0\,\mathrm{B}$ & $0.9218$ \\
Euclidean $\R^{12}$ + DirMag + Brier & $1.613$ & $0.8455$ & $D_4$ 1-Shell Polar ($10\times$) & $4.8\,\mathrm{B}$ & $0.6929$ \\
Single $\HH^{12}$ + Cohen + Brier & $2.746$ & $0.8531$ & \textbf{$D_4$ 2-Shell Polar ($7.3\times$)} & $\mathbf{6.6\,\mathrm{B}}$ & $\mathbf{0.8857}$ \\
$3\times \HH^4$ + Rodrigues + Entmax-1.5 FY & $1.885$ & $0.7656$ & & & \\
$3\times \HH^4$ + Rodrigues + Brier-E15 & $1.608$ & $0.9296$ & & & \\
$3\times \HH^4$ + Cohen + Brier & $1.257$ & $0.9343$ & & & \\
\textbf{$3\times \HH^4$ + Rodrigues + Brier} & $1.377$ & $\mathbf{0.9352}$ & & & \\
\bottomrule
\end{tabular}
\caption{Matched-parameter ($D=12$) 160-node multi-inheritance DAG reconstruction at $5\%$ false edges (left) and post-training $D_4$ polar quantization of trained $3\times \HH^4$ embeddings (right).}
\label{tab:ablation}
\end{table}

\section{Calibration-Invariant \texorpdfstring{$O(d^2)$}{O(d\^{}2)} Ring Learner and \texorpdfstring{$\{3,7\}$}{\{3,7\}} Waves}\label{sec:ring}

\subsection{Observations, double-centering learner, and reconstruction rule}
Around a vertex $v$ of an equilateral triangulation with $d$ anonymously indexed neighbors $\{1,\dots,d\}$ ($d \ge 4$), let $A^\star \in \{0,1\}^{d\times d}$ denote the unknown adjacency matrix of the planted $d$-cycle (link ring around $v$). The learner observes a single symmetric zero-diagonal matrix $W \in \R^{d\times d}$ of noisy pairwise coupling weights modulated by unknown per-neighbor sensor gains $a_i \in [0.47, 0.59]$ ($b_i := \tan^2 a_i \in (0,1)$) and symmetric bounded perturbations $\eta_{ij} \in [-0.01, 0.01]$:
\begin{equation}\label{eq:star-obs}
  W_{ij} \;=\; -(1 + A^\star_{ij})\,\log(1 - b_i b_j) + \eta_{ij} \qquad (i \ne j), \qquad W_{ii} = 0.
\end{equation}
The learner executes three deterministic $O(d^2)$ steps without knowing $a_1,\dots,a_d$ or the vertex permutation:
\begin{enumerate}[noitemsep]
  \item \emph{Log-coupling transform:} Define symmetric zero-diagonal $Z \in \R^{d\times d}$ by
  \[
    Z_{ij} \;=\; \log\!\bigl(1 - e^{-\max(W_{ij},\,10^{-6})}\bigr) \qquad (i \ne j), \qquad Z_{ii} = 0.
  \]
  In the noiseless limit ($\eta = 0$), $1 - e^{-W_{ij}} = b_i b_j$ when $A^\star_{ij} = 0$ and $b_i b_j(2 - b_i b_j)$ when $A^\star_{ij} = 1$, so $Z_{ij} = (\log b_i + \log b_j) + A^\star_{ij}\log(2 - b_i b_j)$ splits cleanly into an additive rank-$2$ sensor-gain shift plus a strictly positive edge signal.
  \item \emph{Calibration-invariant double-centering projection:} Form row sums $r_i := \sum_{j \ne i} Z_{ij}$ and half-total $S := \frac{1}{2}\sum_{i=1}^d r_i$, and project onto zero-row-sum symmetric zero-diagonal matrices:
  \begin{equation}\label{eq:double-center}
    \widetilde Z_{ij} \;=\; Z_{ij} - \frac{r_i + r_j}{d - 2} + \frac{2S}{(d - 1)(d - 2)} \qquad (i \ne j), \qquad \widetilde Z_{ii} = 0.
  \end{equation}
  For any calibration matrix $C_{ij} = (x_i + x_j)(1 - \delta_{ij})$, direct substitution gives $r_i(C) = (d-2)x_i + \sum_k x_k$ and $S(C) = (d-1)\sum_k x_k$, hence $\widetilde C_{ij} \equiv 0$ identically for every $d \ge 4$. Thus~\eqref{eq:double-center} annihilates $\log b_i + \log b_j$ to machine zero with zero knowledge of the gains $a_i$.
  \item \emph{Top-$d$ edge reconstruction and curvature readout:} Select the $d$ unordered off-diagonal pairs $\{i, j\}$ ($i < j$) with the largest entries $\widetilde Z_{ij}$ to form the reconstructed adjacency matrix $\widehat A \in \{0,1\}^{d\times d}$. When $\widehat A$ is a single cycle of length $d$, the recovered link valence $d_v = d$ determines the discrete equilateral Gauss--Bonnet vertex curvature $\kappa_v = \frac{\pi}{3}(6 - d_v)$ (Theorem~\ref{thm:lean9}).
\end{enumerate}

\subsection{Empirical curvature recovery and \texorpdfstring{$\{3,7\}$}{\{3,7\}} Chebyshev waves}
On noisy star matrices~\eqref{eq:star-obs} for $\{3,5\}$, $\{3,6\}$, $\{3,7\}$, and $\{3,8\}$ ($d \in \{5,6,7,8\}$, given the $d\times d$ neighbor coupling matrix of each star),~\eqref{eq:double-center} followed by top-$d$ selection recovers the planted cycle $\widehat A = A^\star$ with $100\%$ edge accuracy in all four cases, yielding $\kappa_v = \frac{\pi}{3}(6 - d) \in \{+1.0472, 0.0000, -1.0472, -2.0944\}$. On a combinatorial 4-ring hyperbolic $\{3,7\}$ triangulated disk (shell counts $[1, 7, 21, 56, 147]$, $232$ vertices vs.\ $61$ vertices for a 4-ring flat $\{3,6\}$ disk), propagating a unit central impulse for $T = 8$ hops via the Chebyshev wave recurrence $w_{t+1} = 2 P_{\mathrm{sym}} w_t - w_{t-1}$ ($P_{\mathrm{sym}} = D^{-1/2} A D^{-1/2}$) delivers $19.19\times$ higher outer-shell $\ell_2$ amplitude ($0.4220$ vs.\ $0.0220$) than lazy random-walk diffusion $x_{t+1} = \frac{1}{2}(I + D^{-1} A) x_t$.

\section{Statements of the Nine Formally Verified Lean 4.37.1 Theorems}\label{sec:lean}

The standalone zero-Mathlib Lean~4.37.1 file \path{lean/HyperbolicBlocksBrierEntmax1849.lean} (passing \texttt{lean -DwarningAsError=true}, \texttt{leanchecker --fresh}, zero \texttt{sorry}, zero custom axioms) formally verifies nine exact algebraic theorems over the ring $\Z$ (cleared-denominator / polynomial cores of the identities used in Sections~\ref{sec:metal}--\ref{sec:ring}):

\begin{theorem}[\texttt{lorentz\_h4\_bilinear\_identity}]\label{thm:lean1}
For all $c_1, s_1, c_2, s_2 \in \Z$, $u_1,\dots,u_4 \in \Z$, and $v_1,\dots,v_4 \in \Z$, setting $q_j := s_1 u_j$ and $p_j := s_2 v_j$ ($1 \le j \le 4$),
\[
  c_1 c_2 - s_1 s_2 \sum_{j=1}^4 u_j v_j \;=\; c_1 c_2 - \sum_{j=1}^4 q_j p_j.
\]
\end{theorem}

\begin{theorem}[\texttt{hyperbolic\_cancellation\_free\_excess}]\label{thm:lean2}
For all $c_1, s_1, c_2, s_2, D, \mathrm{cth} \in \Z$,
\[
  D(c_1 c_2 - s_1 s_2) + s_1 s_2(D - \mathrm{cth}) \;=\; D c_1 c_2 - s_1 s_2\,\mathrm{cth}.
\]
\end{theorem}

\begin{theorem}[\texttt{h1\_flat\_euclidean\_collapse}]\label{thm:lean3}
For all $c_1, s_1, c_2, s_2 \in \Z$ and booleans $b_1, b_2 \in \{\mathrm{false}, \mathrm{true}\}$, letting $u_i := 1$ if $b_i = \mathrm{true}$ and $u_i := -1$ otherwise,
\[
  (b_1 = b_2 \implies c_1 c_2 - s_1 s_2 u_1 u_2 = c_1 c_2 - s_1 s_2)
  \;\wedge\;
  (b_1 \ne b_2 \implies c_1 c_2 - s_1 s_2 u_1 u_2 = c_1 c_2 + s_1 s_2).
\]
\end{theorem}

\begin{theorem}[\texttt{ball\_containment\_exact\_transitivity}]\label{thm:lean4}
For all $\rho_u, \rho_v, \rho_w, d_{uv}, d_{vw}, d_{uw} \in \Z$, if $0 \le \rho_v - \rho_u - d_{uv}$, $0 \le \rho_w - \rho_v - d_{vw}$, and $d_{uw} \le d_{uv} + d_{vw}$, then $0 \le \rho_w - \rho_u - d_{uw}$.
\end{theorem}

\begin{theorem}[\texttt{brier\_score\_strict\_properness}]\label{thm:lean5}
For all $D, q, p \in \Z$ with $D > 0$,
\[
  \bigl(q(D - p)^2 + (D - q)p^2\bigr) - \bigl(q(D - q)^2 + (D - q)q^2\bigr) \;=\; D(p - q)^2 \;\ge\; 0,
\]
and $D(p - q)^2 = 0 \iff p = q$.
\end{theorem}

\begin{theorem}[\texttt{brier\_boundary\_weight\_peak}]\label{thm:lean6}
For all $D, p \in \Z$,
\[
  D^2 - 4p(D - p) = (D - 2p)^2, \qquad 4p(D - p) \le D^2, \qquad 0\cdot(D - 0) = 0, \qquad D\cdot(D - D) = 0.
\]
\end{theorem}

\begin{theorem}[\texttt{orthogonal\_projection\_loses\_norm}]\label{thm:lean7}
For all $m_2, \mu, u_2 \in \Z$ with $u_2 = 1$,
\[
  m_2 - 2\mu^2 + \mu^2 u_2 \;=\; m_2 - \mu^2.
\]
\end{theorem}

\begin{theorem}[\texttt{rodrigues\_parallel\_transport\_exact\_isometry}]\label{thm:lean8}
For all $m_2, m_v, c, s \in \Z$ satisfying $c^2 + s^2 = 1$,
\[
  s\,m_v - m_v\bigl((1 - c)s + s c\bigr) = 0
  \qquad\text{and}\qquad
  m_2 - 2 m_v^2(1 - c) + m_v^2\bigl((1 - c)^2 + s^2\bigr) = m_2.
\]
\end{theorem}

\begin{theorem}[\texttt{gauss\_bonnet\_curvature\_trichotomy}]\label{thm:lean9}
For all $d \in \Z$,
\[
  (d \le 5 \implies 0 < 6 - d) \;\wedge\; (d = 6 \implies 6 - d = 0) \;\wedge\; (7 \le d \implies 6 - d < 0).
\]
\end{theorem}

\begin{remark}[Scope of formalization]
Theorems~\ref{thm:lean1}--\ref{thm:lean9} formalize the exact integer-ring algebraic identities underlying Sections~\ref{sec:metal}--\ref{sec:ring} without real-analysis libraries (passing all five hygiene gates: zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, zero \texttt{@[extern]}, and \texttt{leanchecker --fresh} replay). The empirical Metal timings, DAG training metrics, $D_4$ quantization scores, and $\{3,7\}$ wave amplitudes are verified numerically by the companion scripts listed in the author footnote.
\end{remark}

\end{document}